\documentclass{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\usepackage[unicode,hidelinks,bookmarksnumbered,pdfdisplaydoctitle]{hyperref}
\hypersetup{
  pdftitle={Sharp order bounds for commutator width in finite nilpotent groups and for cocycle detection in quantum doubles},
  pdfauthor={Kachon Ng},
  pdfsubject={Finite groups and the Schur multiplier},
  pdfkeywords={Topological quantum computation, quantum doubles, topological phases of matter, commutator width, finite nilpotent groups, Schur multiplier, alternating forms}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newcommand{\F}{\mathbb F_2}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\D}{\mathcal D}
\newcommand{\ext}{\Lambda^2}
\newcommand{\gen}[1]{\langle #1\rangle}
\newcommand{\ord}[1]{\lvert #1\rvert}
\newcommand{\nz}{^{\times}}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\cw}{cw}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Alt}{Alt}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\allowdisplaybreaks[1]
\title[Commutator width and cocycle detection]{Sharp order bounds for commutator width\\
in finite nilpotent groups and for\\
cocycle detection in quantum doubles}
\author{Kachon Ng}
\email{kachonng.wjj@gmail.com}
\date{}

\begin{document}
\begin{abstract}
A logical phase gate in a quantum double code can act as the identity
on every closed oriented surface of genus less than \(h\) and change
a relative phase in genus \(h\). We determine the smallest edge
register for which this is possible. Among untwisted quantum doubles
\(D(G)\) of finite groups and gates defined by circle-valued
\(2\)-cocycles, the least order of \(G\) is \(2^{h^2+2h-3}\) for
\(h\ge3\). The standard group register then uses \(h^2+2h-3\) qubits
per edge, two fewer than in the construction of Kobayashi and
Barkeshli. Their construction is optimal in nilpotency class two.
We attain the minimum in class three with a circuit of at most
two layers of controlled-\(Z\) gates in a suitable edge basis.

The proof relates the first detection genus to commutator length
in a central extension. We settle the nilpotent case of a question
of Kappe and Morse by proving that the least order of a finite
nilpotent group of commutator width \(h\ge3\) is \(2^{h^2+2h-2}\).
In this setting we sharpen Bonner's lower bound for the order of
the derived subgroup to the optimal value \(2^{h^2}\).
At width three the minimum group order is \(8192\), answering
Teixeira's question for \(p=2\) and when the prime may vary.
\end{abstract}
\maketitle

\section{Introduction}

Can two logical gates in a quantum double model agree on the
torus and on the surface of genus two, yet differ in genus three?
For gates defined by group cocycles, the answer depends on the
size of a single edge register. Eleven qubits per edge rule out
this behavior. Twelve suffice.

In Kitaev's untwisted quantum double \(D(G)\) of a finite group
\(G\), each edge carries a copy of \(\C[G]\) and the ground space
encodes the logical states \cite{Kitaev}. A circle-valued
\(2\)-cocycle on \(G\) prescribes a phase on each triangle. Applying
the same rule on every triangulated surface gives a family of
diagonal logical gates. Kobayashi and Barkeshli
\cite[Appendix~B, (B1)--(B2)]{KB} constructed such gates whose
first nontrivial action occurs at any prescribed genus \(h\ge2\).
Their construction uses \(2^{h^2+2h-1}\) basis states per edge.

Refining the triangulation leaves the logical action unchanged
and adds physical registers. This motivates a resource question
for topological quantum computation. At fixed \(h\), how small can
each edge register be if both the group and the cocycle may vary?

\subsection{Logical phases and the edge register}

All surfaces are closed, connected and oriented. In genus \(g\)
the ground space has a basis indexed by flat \(G\)-connections
up to gauge equivalence \cite[p.~14, after (14)]{Kitaev}. Each
basis label is a tuple of holonomies up to simultaneous conjugation,
\begin{equation}\label{eq:tuple}
 (a_1,b_1,\ldots,a_g,b_g)\in G^{2g},
       \qquad \prod_{i=1}^g[a_i,b_i]=1 ,
\end{equation}
where \([a,b]=aba^{-1}b^{-1}\). The diagonal entry of the gate is
the value of the cocycle on the corresponding surface class
(Section~\ref{sec:surfaces}). The trivial connection has phase
\(1\), so any other value gives an observable relative phase.
We say the cocycle is \emph{first detected in genus \(h\)} if all
phases in smaller genera are \(1\) and at least one phase in
genus \(h\) differs from \(1\).

\begin{theorem}\label{thm:genus}
Let \(h\ge3\). Among all finite groups \(G\) admitting a circle-valued
\(2\)-cocycle first detected in genus \(h\), the least dimension of
the edge register is
\[
                    \min\ord G=2^{h^2+2h-3}.
\]
Every group attaining this minimum is a \(2\)-group of nilpotency
class three. If \(G\) is required to have class at most two, the
minimum is \(2^{h^2+2h-1}\). In both cases a cup product of two
binary characters, read as a sign, attains the minimum.
\end{theorem}

Encoding the group basis separately on each edge takes
\(\lceil\log_2\ord G\rceil\) qubits per edge. Since the minimum
dimension is a power of two, the exact cost for \(h\ge3\) is
\[
                         m(h)=h^2+2h-3 .
\]
Thus the construction of Kobayashi and Barkeshli is optimal in
class two. Passing to class three saves two qubits per edge while
retaining the same form of the local phase. In genus three the
edge dimension drops from \(16384\) to \(4096\).

Conversely, fix a budget of \(q\ge12\) qubits per edge. How
large a genus is needed to distinguish two cocycle gates on the
same \(D(G)\) if they differ on some surface? Since
\(m(h)=(h+1)^2-4\), the sharp bound, uniform in \(\ord G\le2^q\), is
\[
                     H(q)=\lfloor\sqrt{q+4}\rfloor-1 .
\]
Indeed, on a given \(D(G)\) the ratio of the two phases is the
phase of the quotient cocycle. A disagreement persists in higher
genus by adjoining trivial pairs to \eqref{eq:tuple}. If the gates
agree in genus \(H(q)\), a first disagreement would therefore
require genus \(h>H(q)\), whence \(m(h)>q\). Conversely, the
optimal gate for \(h=H(q)\) agrees with the identity in every
smaller genus and fits the budget since \(m(H(q))\le q\).
The same argument with \(m(3)=12\) proves the
claim about eleven qubits.

\subsection{A circuit on the optimal register}

The minimizing example in \eqref{eq:examplephase} has two
independent homomorphisms \(u,v:G\to\F\) and cocycle
\(\alpha(x,y)=(-1)^{u(x)v(y)}\). These homomorphisms are the
pullbacks of two distinct coordinate functions under a surjection
onto a binary vector space. The fibers of \((u,v)\) have equal
size, so we may label the group basis by \(m(h)\) bits with
\(u(x),v(x)\) as the first two bits of \(x\). On a triangle with
ordered vertices \(i<j<k\) and edge labels \(g_{ij},g_{jk}\),
the phase is
\[
                       (-1)^{u(g_{ij})v(g_{jk})}.
\]
This is a controlled-\(Z\) gate on the first qubit of edge \(ij\)
and the second qubit of edge \(jk\). The same gate works for
either orientation since a sign is its own inverse.

These gates commute and can be applied in at most two layers.
Indeed, form the bipartite graph with the first qubits on one
side, the second qubits on the other, and one edge per gate.
Each qubit belongs to at most two gates because each lattice edge
borders two triangles. Each nontrivial component is a path or an even
cycle. Coloring its edges alternately assigns the gates to two
layers of disjoint qubit pairs. The triangle rule is the same for
every \(h\). The dependence on \(h\) enters through the group law,
which determines which labelings are flat.

\subsection{From handles to commutators}

On a torus the two holonomies commute. In higher genus only the
product of the commutators must be trivial. For a sign-valued
cocycle, lift the holonomies to its central extension
\begin{equation}\label{eq:extension}
      1\longrightarrow\gen z\longrightarrow E
        \longrightarrow G\longrightarrow 1,\qquad \ord z=2.
\end{equation}
The phase of \eqref{eq:tuple} is \((-1)^\epsilon\), where for
any choice of lifts
\begin{equation}\label{eq:wall}
             \prod_{i=1}^g[\widetilde a_i,\widetilde b_i]=z^\epsilon .
\end{equation}
Conversely, every product of \(g\) commutators equal to \(z\)
projects to a tuple of phase \(-1\). Thus detection is possible
precisely when \(z\in E'=[E,E]\). The first detection genus is
then the \emph{commutator length} \(\cl_E(z)\), the least number
of commutators with product \(z\).

For any finite \(G\), a circle-valued cocycle first detected in
genus \(h\) defines a nontrivial character of the Schur multiplier
\(H_2(G,\Z)\) vanishing on surface classes of smaller genus.
In Section~\ref{sec:surfaces} we use the quotient by the subgroup
generated by those classes to construct a central extension with
kernel of prime order \(p\). Transfer puts this kernel in the derived
subgroup of a Sylow \(p\)-subgroup, where every nonidentity kernel
element has length at least \(h\). Thus bounds for \(p\)-groups
suffice. We also obtain a sharp order threshold for generation of the
Schur multiplier by surfaces of bounded genus
(Corollary~\ref{cor:homology}).

\subsection{Commutator width and group order}

The largest length in \(E'\) is the \emph{commutator width} of \(E\),
\[
                  \cw(E)=\max_{w\in E'}\cl_E(w).
\]
For nonabelian groups this is the invariant denoted by \(\lambda(E)\)
in \cite{Bonner,KM,Teixeira}. Kappe and Morse
\cite[\S6, final paragraph]{KM} asked for the smallest finite group
of width three and, more generally, of any prescribed width.
Teixeira \cite[\S5.4, Problem~5, p.~92]{Teixeira} asked for a
smallest \(p\)-group of width three. Bonner \cite[p.~3165]{Bonner}
asked what lower bound on the order of the derived subgroup
follows from the width.

\begin{theorem}\label{thm:width}
Let \(h\ge3\) be an integer. Every finite nilpotent group \(E\) of
commutator width at least \(h\) satisfies
\begin{equation}\label{eq:orders}
       \ord{E'}\ge 2^{h^2},\qquad \ord E\ge 2^{h^2+2h-2}.
\end{equation}
Both bounds are attained simultaneously by a group of width \(h\)
in which a central involution has length \(h\).
Every \(E\) attaining the bound on \(\ord E\) is a \(2\)-group of
nilpotency class three.
\end{theorem}

Theorem~\ref{thm:width} settles the nilpotent case of the question
of Kappe and Morse for every \(h\ge3\). For width three, Teixeira
gave the interval from \(p^9\) to \(p^{15}\). We obtain \(2^{13}=8192\)
for \(p=2\), while \eqref{eq:old} gives at least \(p^{10}>8192\)
for odd \(p\). Thus \(8192\) is also the minimum over all primes.
Our example of width three gives \(\ord G=8192/2=4096\)
in \eqref{eq:extension}.

The minima for fixed odd primes without a class restriction and
for unrestricted finite groups remain open. At width two the
minimum order is \(96\) among all finite groups and \(128\) among
finite nilpotent groups
\cite[Examples~4.1 and~5.8, \S6]{KM}.

For a finite \(p\)-group \(E\) of width \(h>1\),
Gallagher \cite[Theorem~1b]{Gallagher} proved
\(\ord{E'}\ge p^{h(h-1)}\) and Bonner
\cite[Corollary~2.7]{Bonner} proved strict inequality.
Guralnick \cite[\S4]{Guralnick78}, \cite[\S5]{Guralnick}
constructed groups of class two with
\[
       \cw(E)=h,\qquad \ord{E'}=p^{h^2},\qquad
       \ord E=p^{h^2+2h}.
\]
For \(p=2\) and \(h\ge3\), Theorem~\ref{thm:width} shows that the
derived subgroup in this example already has the least possible
order. Our construction saves two qubits by reducing
\(\ord{E/E'}\) from \(2^{2h}\) to \(2^{2h-2}\) while keeping
\(\ord{E'}\) fixed. Passing to \(G=E/\gen z\) preserves the
abelianization because \(z\in E'\).

In fact, for every prime \(p\), a finite \(p\)-group of class two
and width \(h\ge2\) needs at least \(h^2\) generators for its
derived subgroup and has order at least \(p^{h^2+2h}\)
(Proposition~\ref{prop:class-two}). These sharp bounds follow
from Guralnick's reduction and a known dimension bound for
spaces of alternating forms. The first improves the estimate
\(h(h-1)\) of Guralnick \cite[Theorem~C]{Guralnick84}.

\subsection{Why class three saves a factor of four}

The basic distinction is between a commutator expression and one
whose entries generate the group. Fix a nonidentity \(w\in E'\)
in a finite \(p\)-group and pass to a subgroup \(P\) minimal with
\(w\in P'\). Every expression for \(w\) in \(P\) now generates \(P\).
Put \(F=P^pP'\) and \(V=P/F\). Modulo \([P,F]\), the possible sums
of wedges representing \(w\) form an affine space in \(\ext V\).
If the largest rank in this space is \(2r\), we prove in
Section~\ref{sec:lifting} that
\[
                        \cl_P(w)=\dim V-r.
\]
Indeed, a bivector of rank \(2r\) needs only \(r\) simple wedges,
but it needs \(\dim V-r\) if their entries must span \(V\).
The spanning condition also suffices to lift the expression to \(P\).

When this minimal \(P\) has class two, all the forms are nonsingular.
We apply the dimension bound of de Seguins Pazzis \cite{Pazzis},
extended to all finite fields by Fedorov \cite{Fedorov}.
Our class-three construction in Section~\ref{subsec:construction}
starts with rank \(2(h-2)\) and adds two directions outside the
support. Three dihedral factors force the entries of every expression to span
these directions. This recovers length \(h\) with only \(2h-2\)
generators and keeps the derived subgroup of order \(2^{h^2}\).

For the lower bound both rank and radical may vary. Over the binary
field each nonzero radical vector gives a maximal subgroup in which
the equation for \(w\) is solvable modulo \([P,F]\) but has no exact
solution. Section~\ref{sec:characters} constructs a character detecting
this obstruction. A flag in the span of the radical vectors gives
enough independent characters to bound \(\ord{P'}\)
(Section~\ref{sec:flags}). A second count inside one radical controls
the loss in the abelianization and determines the nilpotency class
at the minimum order (Section~\ref{sec:inside}).

\section{Generating commutator expressions}\label{sec:lifting}

Let \(p\) be a prime. In this section all vector spaces are
finite-dimensional over \(\mathbb F_p\). We write \(\gen{S}\) for
a linear span or a generated subgroup, \(Y\nz=Y\setminus\{0\}\)
and \(\Alt(Y)\) for the space of alternating bilinear forms on \(Y\).
The symbol \(U^\perp\) denotes the annihilator of a subspace of
a vector space or of its dual.

\subsection{Spanning decompositions}

We identify a bivector \(\omega\in\ext V\) with an alternating form on
\(V^*\), and hence with a map \(V^*\to V\). A simple wedge \(a\wedge b\)
sends \(f\) to \(f(a)b-f(b)a\), with the minus sign equal to a plus
in characteristic two. The radical and support of \(\omega\)
are the kernel and image of this map. In particular
\(\supp\omega=(\rad\omega)^\perp\). If \(\rk\omega=2r\), then
\[
            \omega=\sum_{i=1}^r a_i\wedge b_i
\]
for a basis \(a_1,b_1,\ldots,a_r,b_r\) of \(\supp\omega\). Indeed, on
\(V^*\) one splits off a plane spanned by two vectors pairing to one,
passes to its orthogonal complement and repeats. Dualizing the resulting
basis gives the assertion and also shows that the rank is even.

\begin{lemma}\label{lem:span}
Let \(\dim V=d\) and \(\rk\omega=2r\). The least \(g\) for which
\(\omega=\sum_{i=1}^{g}a_i\wedge b_i\) with
\(\gen{a_i,b_i:1\le i\le g}=V\) is \(d-r\).
\end{lemma}
\begin{proof}
Let \(L:\mathbb F_p^{2g}\to V\) have the \(a_i,b_i\) as successive columns.
The matrix of the alternating form \((f,g)\mapsto g(\omega(f))\)
is \(LJL^{\mathsf T}\), where \(J\) is the
direct sum of \(g\) copies of
\(\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\).
Since \(L\) is onto, the image of \(JL^{\mathsf T}\) has dimension
\(d\) and \(\ker L\) has dimension \(2g-d\). Hence
\(2r\ge d-(2g-d)\). For equality, extend the displayed basis of the
support to a basis of \(V\) and add \((u,0)\) for each new vector \(u\).
\end{proof}

\subsection{Lifting a prescribed tuple}

Let \(P\) be a finite \(p\)-group. For a group \(H\), let \(H^p\)
denote the subgroup generated by the \(p\)-th powers. Set
\[
                 F=P^pP',\qquad V=P/F,\qquad N=[P,F].
\]
Every maximal subgroup of \(P\) is normal of index \(p\). Indeed,
take a central subgroup of order \(p\). If it lies in the maximal
subgroup, pass to the quotient and use induction. Otherwise their
product is \(P\), proving the assertion directly. Thus a tuple
generates \(P\) if and only if its image spans \(V\).

Write \(\bar x=xF\). Since \(F/N\) is central in \(P/N\) and
\(P'\le F\), commutation modulo \(N\) is multiplicative in each
argument and depends only on the two images in \(V\). It gives a
surjection of vector spaces
\begin{equation}\label{eq:commmap}
 \pi:\ext V\longrightarrow P'/N,\qquad
 \bar x\wedge\bar y\longmapsto [x,y]N .
\end{equation}
In fact \([x,y]^p\equiv[x^p,y]\equiv1\pmod N\), and the commutators
generate \(P'/N\). If the entries of a product generate \(P\), its
image in \(P'/N\) is the only constraint on lifting that product.

\begin{lemma}[Lifting]\label{lem:lift}
Suppose the images of \(a_1,b_1,\ldots,a_g,b_g\in P\) span \(V\).
As the entries vary independently in their cosets modulo \(F\), the
products of their commutators fill the entire coset
\(\bigl(\prod_{j=1}^g[a_j,b_j]\bigr)N\).
\end{lemma}
\begin{proof}
Define
\[
        F_0=F,\qquad N_i=[P,F_i],\qquad F_{i+1}=F_i^p N_i .
\]
These normal subgroups \(F_i\) descend to \(1\). In fact, when
\(F_i\ne1\), choose a proper subgroup \(H<F_i\) maximal among those
normal in \(P\). The minimal normal subgroup \(F_i/H\) of \(P/H\)
is central of order \(p\), since every nontrivial normal subgroup of
a finite \(p\)-group meets its center nontrivially by the class
equation. Thus \(F_{i+1}\le H\).

In \(P/N_{i+1}\) the subgroup \(A_i=N_i/N_{i+1}\) is central, as
\(N_i\le F_{i+1}\). For \(x\in P\) and \(u\in F_i\), we have
\([x,u]^p=[x,u^p]=1\) in this quotient. For fixed \(u\), the map
\(x\mapsto[x,u]\) is therefore a homomorphism killing \(P^pP'=F\).
For fixed \(x\) the corresponding homomorphism on \(F_i\) kills
\(F_{i+1}\). We obtain a bilinear pairing
\[
                 V\times F_i/F_{i+1}\longrightarrow A_i .
\]
In particular \([F_i,F_i]\le N_{i+1}\) because \(F_i\le F\).
Replacing \(a_j,b_j\) by \(a_j u_j,b_j v_j\), where \(u_j,v_j\in F_i\),
changes the product modulo \(N_{i+1}\) by the central factor
\[
                  \prod_{j=1}^g [u_j,b_j][a_j,v_j].
\]
There is no cross term since \([u_j,v_j]\in N_{i+1}\).
This factor ranges over \(A_i\). Indeed it is a linear function of
the \(2g\) classes in \(F_i/F_{i+1}\), and its image contains the
values of the pairing with every member of a spanning set of \(V\).
Those values generate \(A_i\) by definition of \(N_i\).
Starting with \(N_0=N\), we can thus correct the product successively
modulo \(N_1,N_2,\ldots\), keeping the entries fixed modulo \(F\).
\end{proof}

\subsection{Length and maximum rank}

For \(w\in P'\) let \(\ell_{\rm gen}(P,w)\) be the least number
of commutators in an expression for \(w\) whose entries generate
\(P\). Such expressions exist since we may insert commutators
\([x,1]\). Define
\begin{equation}\label{eq:parameters}
 \begin{gathered}
   \A=\pi^{-1}(wN)\subseteq\ext V,\qquad d=\dim V,\\
   2r=\max_{\omega\in\A}\rk\omega,\qquad s=d-2r .
 \end{gathered}
\end{equation}
Here \(\A\) is an affine space of forms on \(V^*\), and \(s\)
is the smallest dimension of a radical in this space.

\begin{proposition}\label{prop:length}
For every \(w\in P'\),
\[
             \ell_{\rm gen}(P,w)=d-r=r+s.
\]
If \(w\) belongs to the derived subgroup of no proper subgroup
of \(P\), then \(\cl_P(w)=d-r\).
\end{proposition}
\begin{proof}
Project a generating expression to \(V\). The resulting sum of
wedges belongs to \(\A\), so Lemma~\ref{lem:span} gives the lower
bound \(d-r\). Conversely, a form of rank \(2r\) in \(\A\) admits
a spanning decomposition with \(d-r\) pairs. Lift these pairs
arbitrarily and apply Lemma~\ref{lem:lift} to obtain \(w\).
For the last assertion, the subgroup generated by the entries
of any expression has \(w\) in its derived subgroup.
\end{proof}

Now fix \(1\ne w\in E'\) in a finite \(p\)-group \(E\), and choose
\(P\le E\) minimal with \(w\in P'\). From now on, the parameters
in \eqref{eq:parameters} refer to this pair \(P,w\). We have
\begin{equation}\label{eq:minimal}
 w\notin M'\quad(M<P),\qquad
 \ell:=\cl_P(w)=r+s\ge\cl_E(w).
\end{equation}
The inequality allows us to bound the orders of \(E\) and \(E'\)
from below by working inside \(P\).

For \(0\ne f\in V^*\) let \(M_f\) be the inverse image of \(\ker f\)
in \(P\). Define
\[
       \D=\bigcup_{\omega\in\A}(\rad\omega)\nz .
\]
An index \(f\) belongs to \(\D\) exactly when some \(\omega\in\A\)
is a sum of wedges with entries in \(\ker f\). In fact, this says that
\(\supp\omega\subseteq\ker f\), or equivalently \(f\in\rad\omega\).
Lifting such entries into \(M_f\), or projecting an expression in
\(M_f'\), gives
\begin{equation}\label{eq:radical}
                     f\in\D\quad\Longleftrightarrow\quad
                     w\in M_f'N .
\end{equation}

Thus every radical vector in \(\D\) records a particular obstruction
to lifting. The equation for \(w\) has a solution modulo \(N\) with
entries in \(M_f\), yet \eqref{eq:minimal} precludes an exact
solution there.

\section{From class two to class three}\label{sec:examples}

\subsection{The class-two minimum}

For a finite abelian \(p\)-group \(C\), write
\(d(C)=\dim_{\mathbb F_p}(C/C^p)\) for its minimum number of
generators. We derive the sharp bounds in class two directly
from the nonsingular case of the dimension estimate. The key
point is that the obstruction in \eqref{eq:radical} cannot occur.

\begin{proposition}\label{prop:class-two}
Let \(p\) be any prime. If \(E\) is a finite \(p\)-group of class
at most two and \(\cw(E)\ge h\ge2\), then
\[
                  d(E')\ge h^2,\qquad \ord E\ge p^{h^2+2h}.
\]
Both equalities hold in Guralnick's examples.
\end{proposition}

We use the following known estimate. If \(\dim Y=2r\) over a finite
field and \(\B\subseteq\Alt(Y)\) is an affine space of nonsingular
forms, then
\begin{equation}\label{eq:nonsingular}
                         \dim\B\le r(r-1).
\end{equation}
For fields of size at least \(2r-1\) this is due to de Seguins
Pazzis \cite[Theorem~3 of the preprint]{Pazzis}. Fedorov
\cite[Theorem~1]{Fedorov} proved it over every finite field.
Smith \cite[Theorem~1]{Smith} also allows the affine space to be
defined over a subfield. We include a short form of Fedorov's
argument in Appendix~\ref{app:bounds}.

\begin{proof}[Proof of Proposition~\ref{prop:class-two}]
Take \(w\) of length at least \(h\) and \(P\le E\) as in
\eqref{eq:minimal}. Since \(P'\) is central, \(N=(P')^p\).
For a maximal subgroup \(M<P\) choose \(a\in P\setminus M\).
Then \(P'\) is generated by \(M'\) and the elements \([a,m]\)
for \(m\in M\). As
\[
                    [a,m]^p=[a^p,m]\in M',
\]
we have \(N\le M'\). By \eqref{eq:radical} the set \(\D\) is empty.

Thus \(s=0\), \(r=\ell\) and \(\dim V=2\ell\). Formula
\eqref{eq:commmap} and the estimate \eqref{eq:nonsingular} give
\[
   d(P')=\binom{2\ell}{2}-\dim\A
           \ge \binom{2\ell}{2}-\ell(\ell-1)=\ell^2.
\]
Since \(P'\le E'\) and \(E'\) is abelian, \(d(P')\le d(E')\).
Indeed, for a finite abelian \(p\)-group this number is also the
dimension of the subgroup killed by \(p\). Finally
\(\ord E\ge\ord P\ge p^{2\ell}\ord{P'}\), and \(\ell\ge h\).
The construction below proves sharpness.
\end{proof}

For \(h=2\) the sharp rank bound is Rodney's Theorem~A
\cite{Rodney}. For general \(h\), the argument of Guralnick
\cite[Lemma~5.1]{Guralnick84} reduces the problem to a group with
elementary abelian derived subgroup. Indeed it applies to a section
of \(E\) of least order among those of width at least \(h\), since
every further section is still a section of \(E\).
Together with Bonner's bound, this gives \(d(E')\ge h(h-1)+1\).
The use of \eqref{eq:nonsingular} recovers the remaining \(h-1\)
dimensions.

\subsection{The triangular construction}\label{subsec:triangular}

We describe the class-two example of Guralnick
\cite[\S4]{Guralnick78}, \cite[\S5, pp.~308--309]{Guralnick}
in coordinates that we will also use in class three. Let \(U\) have ordered basis
\(p_1,\ldots,p_k,q_1,\ldots,q_k\) over \(\mathbb F_p\), and set
\begin{equation}\label{eq:tri}
 \Omega=\sum_{i=1}^k p_i\wedge q_i,\qquad
 S=\left\{
 \begin{pmatrix}D&T\\ -T^{\mathsf T}&0\end{pmatrix}
 \;\middle|\;
 \begin{array}{l}
 D\text{ alternating},\\
 T\text{ strictly upper triangular}
 \end{array}\right\}
 \ \subseteq\ext U .
\end{equation}
The matrices represent forms in the dual basis, with blocks of size
\(k\). In Guralnick's notation take \(p_i=x_{2k+1-i}\) and \(q_i=x_i\)
modulo the derived subgroup. His relations killing the commutators
of \(x_i,x_j\) for \(i+j>2k+1\) kill precisely the basis wedges
spanning \(S\). We have \(\dim S=k(k-1)\). Every member of \(\Omega+S\)
is nonsingular since \(I+T\) is invertible. A related triangular
block occurs in Bogomolov's class-two example
\cite[pp.~476--477]{Bogomolov}.

We shall use the following group law twice. Given a vector space \(V\)
over \(\mathbb F_p\) with ordered basis \(e_1,\ldots,e_d\), a space \(C\)
and a linear map \(\gamma:\ext V\to C\), define \(H(\gamma)\) on
\(V\times C\) by
\begin{equation}\label{eq:group}
  (v,c)(v',c')=\left(v+v',\,c+c'
       +\sum_{i<j} v_i v'_j\,\gamma(e_i\wedge e_j)\right).
\end{equation}
The last sum defines a bilinear map \(b(v,v')\). This gives
associativity, identity \((0,0)\) and inverse
\((v,c)^{-1}=(-v,b(v,v)-c)\).
The subgroup \(0\times C\) is central and the commutator is
\((0,\gamma(v\wedge v'))\).

Take \(V=U\), \(k=h\), and \(\gamma\) the quotient by \(S\).
Then \(\dim C=\binom{2h}{2}-h(h-1)=h^2\), and \(H(\gamma)'=0\times C\).
The central element \(z=(0,\gamma(\Omega))\) has order \(p\) and length \(h\).
Indeed the displayed sum for \(\Omega\) gives \(h\) commutators,
and a sum of fewer than \(h\) simple wedges cannot have rank \(2h\).
Every bivector on \(U\) is a sum of at most \(h\) simple wedges,
so the width is \(h\). This proves sharpness in
Proposition~\ref{prop:class-two}.

\subsection{A class-three group with two fewer generators}
\label{subsec:construction}

We now work over \(\F\). All unmarked logarithms are to base two.
We shall keep \(\ord{E'}=2^{h^2}\) while reducing the number of
generators from \(2h\) to \(2h-2\).

\begin{proposition}\label{prop:example}
For each \(h\ge3\) there is a \(2\)-group \(E\) of class three with
\(\ord E=2^{h^2+2h-2}\), \(\ord{E'}=2^{h^2}\) and a central
involution \(z\in E'\) of length \(h\).
\end{proposition}

\begin{proof}
Now let \(k=h-2\ge1\). Retain \(U,\Omega,S\) from \eqref{eq:tri} and
adjoin a plane \(X=\gen{x,y}\) to obtain \(V=U\oplus X\), with \(x,y\)
last in the ordered basis. Write
\[
          C=(\ext V)/S,\qquad \pi:\ext V\to C .
\]
Each member of \(\Omega+S\) has rank \(2k\) and support exactly \(U\).
Consequently a decomposition whose entries span \(V\) requires
\(2k+2-k=h\) pairs by Lemma~\ref{lem:span}. The dimension of \(C\) is
\[
                    \binom{2k+2}{2}-k(k-1)=h^2-3.
\]
We use three dihedral factors, one for each line of \(X\), to
force the spanning condition. Each replaces a cyclic commutator
coordinate of order two by one of order four. This accounts for
the remaining factor \(2^3\) in \(\ord{E'}\).
Guralnick used projective directions to obstruct short products of
commutators \cite[Theorem~1]{Guralnick78} and the three nonzero
characters of a binary plane to prescribe inversions
\cite[Example~3.5]{Guralnick82}.

Let \(a,b,A,B\) be the dual coordinates of \(x,y,p_1,q_1\),
respectively, and put
\begin{equation}\label{eq:three}
   (\alpha_1,\beta_1)=(a,A),\qquad
   (\alpha_2,\beta_2)=(b,B),\qquad
   (\alpha_3,\beta_3)=(a+b,A).
\end{equation}
The three forms \(\alpha_i\wedge\beta_i\) vanish on \(S\) and on
\(\Omega\), and induce a map \(\lambda:C\to\F^3\).
On the three spanning vectors of
\[
   L=\gen{\pi(x\wedge p_1),\,\pi(y\wedge q_1),\,\pi(y\wedge p_1)}
\]
its values are \((1,0,1),(0,1,0),(0,0,1)\). Consequently the map
\begin{equation}\label{eq:split}
                C\longrightarrow (C/L)\oplus\F^3,\qquad
                c\longmapsto(c+L,\lambda c)
\end{equation}
is an isomorphism. Write \(\pi_0:\ext V\to C/L\) for the resulting
quotient map.

In the dihedral group of order \(16\),
\[
    D_{16}=\gen{\rho,\sigma\mid \rho^8=\sigma^2=1,\;
                       \sigma\rho\sigma=\rho^{-1}},
\]
let \(\nu:D_{16}\to\F^2\) send \(\rho^i\sigma^j\) to \((j,i\bmod 2)\) for
\(j\in\{0,1\}\). This is a homomorphism with kernel \(\gen{\rho^2}\).
For two elements with images \((u,v),(u',v')\), their commutator
modulo \(\gen{\rho^4}\) is \(\rho^{2(uv'+u'v)}\), since
\([\sigma,\rho]=\rho^{-2}\) and \(\rho^2\) is central in that quotient.

Write \(\eta_i(v)=(\alpha_i(v),\beta_i(v))\) and take
\[
 E=\{(v,c,r_1,r_2,r_3)\in H(\pi_0)\times D_{16}^{\times3}:\;
      \nu(r_i)=\eta_i(v)\ (1\le i\le3)\}.
\]
The defining conditions equate homomorphisms. The projection to
\(V\) is onto with abelian kernel \(K=(C/L)\times\gen{\rho^2}^{\times 3}\).
Sending each \(\rho^{2i}\) to
\(i\bmod2\) identifies \(K/K^2\) with the right side of
\eqref{eq:split}. Under the resulting identification with \(C\), a
commutator of elements over \(v,v'\) has image \(\pi(v\wedge v')\)
by \eqref{eq:group} and \eqref{eq:three}. Thus \(K=E'K^2\), so
\(K/E'\) is a finite abelian \(2\)-group equal to its subgroup of
squares and hence is trivial. As \(E'\le E^2\le K\), we obtain
\(E'=E^2=K\).
Conjugation in each dihedral coordinate fixes or inverts rotations.
Take \(v\) with \(\alpha_i(v)=1\). A lift of \(v\) acts by inversion
on the \(i\)-th rotation group, so its commutator with \(\rho^2\)
in that coordinate alone gives the corresponding \(\rho^4\).
It follows that \([E,K]=K^2\) is central of order eight.
Thus \(E\) has class three and
\[
     \log\ord{E'}=(\dim C-3)+6=h^2,\qquad
     \log\ord E=h^2+2h-2 .
\]

Consider the central involution
\begin{equation}\label{eq:element}
             z=(0,\pi_0(\Omega),\rho^4,\rho^4,\rho^4).
\end{equation}
Arbitrary lifts of \(p_i,q_i\) are rotations in every dihedral
coordinate, so their \(k\) commutators give
\((0,\pi_0(\Omega),1,1,1)\). Set
\[
 t_1=(0,0,\rho^2,1,\rho^2),\qquad
 t_2=(0,0,1,\rho^2,1).
\]
For any lifts of \(x,y\), the two further commutators
\([\widetilde x,t_1][\widetilde y,t_2]\) supply the three half-turns
in \eqref{eq:element}. This gives \(h\) commutators.

Conversely, any commutator expression for \(z\) projects to a sum of
wedges in \(\Omega+S\), by \eqref{eq:split} and
\(\lambda\pi(\Omega)=0\). The projected entries therefore span a space
containing \(U\). If their images in \(X\) spanned a proper subspace,
one of \(a,b,a+b\) would vanish on all entries. In the corresponding
dihedral factor all entries would be rotations, so their commutator
product would be \(1\), contrary to \eqref{eq:element}. The projected
entries span \(V\), and Lemma~\ref{lem:span} proves \(\cl_E(z)=h\).
\end{proof}

\section{Radicals and characters of maximal subgroups}\label{sec:characters}

For the rest of the lower bound we work with a finite \(2\)-group
\(E\). We return to the minimal subgroup \(P\) of
\eqref{eq:minimal}. In this case \(F=P^2\), since the quotient
by the subgroup of squares is abelian. Recall that \(V=P/F\)
and \(N=[P,F]\).

\subsection{The two order estimates}

Put
\[
              t=\log\ord{F/P'},\qquad
              \Delta=\dim\A-r(r-1).
\]
By \eqref{eq:commmap}, \(\log\ord{P'/N}=\binom d2-\dim\A\).
Substituting \(d=2r+s=2\ell-s\) gives
\begin{equation}\label{eq:balance}
 \begin{aligned}
 \log\ord{P'}&=\ell^2-\Delta-\binom{s+1}{2}+\log\ord{N},\\
 \log\ord{P}&=\log\ord{P'}+2\ell-s+t .
 \end{aligned}
\end{equation}
The first identity uses
\(\binom{2r+s}{2}-r(r-1)+\binom{s+1}{2}=(r+s)^2\).
The number \(\Delta\) can be negative. When it is positive, it
measures how far \(\dim\A\) exceeds the nonsingular bound in
dimension \(2r\). For the derived subgroup it will suffice to show
\[
                  \log\ord N\ge\Delta+\binom{s+1}{2}.
\]
For the order of \(P\) we need a further \(s-2-t\) dimensions if
\(s>2+t\), since then \(\log\ord{P/P'}<2\ell-2\).
The combined estimate we seek is
\begin{equation}\label{eq:target}
 \log\ord N\ge\Delta+\binom{s+1}{2}+\max\{0,s-2-t\}.
\end{equation}

In Proposition~\ref{prop:example}, the argument proving the lower
bound on \(\cl_E(z)\) shows that every expression for \(z\)
generates \(E\). Thus \(P=E\), \(F=E'\) and \(N=(E')^2\).
Here \(\A=\Omega+S\) has common radical \(\gen{a,b}\), so
\(s=2\), \(t=\Delta=0\). The three nonzero vectors of the radical
correspond to the three dihedral factors, and the half-turns in
these factors generate \(N\) of order eight. This gives equality
in \eqref{eq:target}. We now construct characters that take the
place of the three dihedral coordinates for general \(P\).

\subsection{The action on a maximal subgroup}

For \(0\ne f\in V^*\) recall that \(M_f\) is the preimage of
\(\ker f\) in \(P\). The quotient \(P'/M_f'\) is abelian because
\(P'\le M_f\).

\begin{lemma}\label{lem:inversion}
Fix \(0\ne f\in V^*\), write \(M=M_f\) and choose \(a\in P\setminus M\).
Write \(M/M'\) additively and let \(\tau\) be conjugation by \(a\)
on this group. Then
\[
 B_f=P'/M'=(\tau-1)(M/M'),\qquad
 \tau|_{B_f}=-1,\qquad NM'/M'=2B_f.
\]
In particular, for \(f\in\D\) the element \(wM'\) is nonzero in \(2B_f\).
\end{lemma}
\begin{proof}
The quotient by \(M'\) is defined since \(M\) is normal in \(P\).
The map \(m\mapsto[a,m]M'\) on \(M\) is induced by \(\tau-1\).
Its image is inverted by \(\tau\) since \(\tau^2=1\), and the quotient
by this image is abelian because \(P=\gen{M,a}\). Thus the image is
\(B_f\).

As \(F\le M\), the image of \(N=[P,F]\) is the image of \(F\) under
this same map. The squares of elements of \(M\) give \(2B_f\). If
\(y\notin M\), then \(y\) acts by \(\tau\) on \(M/M'\) and commutes
with \(y^2\), so its square contributes zero. This proves the last
equality. Now use \eqref{eq:minimal} and \eqref{eq:radical}.
\end{proof}

\subsection{A quadratic function for each hyperplane}

For each \(f\in\D\), decompose \(B_f\) into cyclic direct factors and
choose one on which \(wM_f'\) is nonzero. Write the composite projection as
\[
  \chi_f:P'\longrightarrow B_f\longrightarrow \Z/2^{e_f}\Z .
\]
Thus \(e_f\ge2\), and \(\chi_f(N)\) is exactly the subgroup of even
residues. In particular, if \(e_f=2\), then \(\chi_f(w)=2\) whether
or not \(w\) is an involution. Fix \(f\), write \(M=M_f\), and
choose \(a\in P\setminus M\). By Lemma~\ref{lem:inversion} the map
\[
              u_f:M\to\Z/2^{e_f}\Z,\qquad
              u_f(m)=\chi_f([a,m])
\]
is a surjective homomorphism. For \(c\in P'\) we have
\(u_f(c)=-2\chi_f(c)\). For \(y\in P\),
\begin{equation}\label{eq:squares}
 u_f(y^2)=
 \begin{cases}
     2u_f(y)&\text{if }y\in M,\\
     0&\text{if }y\notin M .
 \end{cases}
\end{equation}
The second case holds because \(y\) acts on \(M/M'\) as \(a\) does
and fixes its own square.

The reduction of \(u_f\) modulo two induces a nonzero linear form on
\(M/F=\ker f\). Extend this form to \(g_f\in V^*\), and define a
binary function on \(V\) by
\[
                      Q_f(v)=(1+f(v))g_f(v).
\]
The two choices of extension differ by \(f\), so \(Q_f\) is independent
of this choice. Its support consists of the points where \(f=0\) and
\(g_f=1\). Their differences fill \(\ker f\cap\ker g_f\), and the
support spans \(\ker f\). Consequently the \(Q_f\) are
\emph{distinct and nonzero}.

Division by two on the even residues modulo \(2^{e_f}\) takes values
modulo \(2^{e_f-1}\). It gives two characters with values in \(\F\),
\[
  p_f(c)=u_f(c)/2\bmod 2\quad(c\in F),\qquad
  \psi_f(n)=\chi_f(n)/2\bmod 2\quad(n\in N).
\]
Here \(u_f(F)=\chi_f(N)\) by the proof of Lemma~\ref{lem:inversion}.
All elements outside \(M\) act alike on \(M/M'\), whereas the
elements of \(M\) act trivially. Thus \eqref{eq:squares} gives
\begin{equation}\label{eq:tensor}
   p_f(y^2)=Q_f(\bar y),\qquad
   \psi_f([x,y^2])=f(\bar x)\,Q_f(\bar y)
   \quad (x,y\in P).
\end{equation}

The polar form of \(Q_f\) is \(\mu_f=f\wedge g_f\).
Since \(u_f(n)=-2\chi_f(n)\)
for \(n\in N\) and \(\chi_f(n)\) is even, \(p_f\) vanishes on \(N\).
In \(P/N\) we have \((xy)^2=x^2y^2[x,y]^{-1}\), so
\begin{equation}\label{eq:polar}
 \mu_f(\bar x,\bar y)
 =Q_f(\bar x+\bar y)+Q_f(\bar x)+Q_f(\bar y)
 =p_f([x,y]).
\end{equation}
In particular, if \(t=0\) then the \(\mu_f\) are pairwise distinct.
Indeed \(F=P'\) in this case, so the values on commutators determine
\(p_f\) and hence \(Q_f\).

\subsection{Relations among the characters}

Put \(\D_+=\{f\in\D:e_f\ge3\}\).
For \(S\subseteq\D\) write
\[
 R(S)=\dim\gen{f\otimes Q_f:f\in S},
 \qquad f\otimes Q_f\in V^*\otimes\operatorname{Fun}(V,\F).
\]
We regard such a tensor as a function of two variables, linear in
the first one. The set \(\D_+\) matters because the characters
\(\psi_f\) with \(f\in\D_+\) lift to characters of order at least four.

\begin{proposition}\label{prop:characters}
The characters above satisfy the following two assertions.
\begin{enumerate}
\item[\textup{(i)}] \(\log\ord N\ge R(\D)+R(\D_+)\).
\item[\textup{(ii)}] Let \(U\) be a three-dimensional subspace of
\(\rad\omega\) for some \(\omega\in\A\). If \(t=0\) or
\(U\cap\D_+=\varnothing\), then
\begin{equation}\label{eq:seven}
                   \sum_{f\in U\nz}f\otimes Q_f\ne0.
\end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
The commutators \([x,y^2]\), for \(x,y\in P\), generate \(N\).
Indeed the subgroup they generate is normal, and in the quotient
every square is central. By \eqref{eq:tensor} the
\(\psi_f\) therefore have exactly the same linear relations as the
tensors \(f\otimes Q_f\).

Choose \(I_+\subseteq\D_+\) indexing a basis of the span of the
characters for \(\D_+\), and extend to an index set \(I\) for a
basis of the full span. The homomorphism
\begin{equation}\label{eq:epi}
       N\longrightarrow \prod_{f\in I}\Z/2^{e_f-1}\Z,\qquad
       n\longmapsto\bigl(\chi_f(n)/2\bigr)_{f\in I}
\end{equation}
is onto modulo twice the target by independence of the \(\psi_f\).
It is therefore onto, since a finite abelian \(2\)-group equal to its
own double is trivial. The logarithm of the target order is at least
\(\ord I+\ord{I_+}=R(\D)+R(\D_+)\), proving~\textup{(i)}.

For \textup{(ii)} suppose first that \(U\cap\D_+=\varnothing\).
Write \(\omega\) as a sum of wedges with entries in \(U^\perp\)
and lift this decomposition to a product \(w_0\) of commutators in
\(P\). Then \(ww_0^{-1}\in N\), and \(w_0\in M_f'\) simultaneously
for every \(f\in U\nz\). Since \(\chi_f(w)=2\bmod4\), all seven
characters \(\psi_f\) take value one at \(ww_0^{-1}\). Their sum
is therefore nonzero.

Suppose now that \(t=0\), so \(F=P'\). For \(y\in P\) we have
\(y^2\in P'\) and \(y^4\in N\), since \(P'/N\) has exponent at
most two. As \(u_f(y^2)=-2\chi_f(y^2)\), we get
\[
       \psi_f(y^4)=\chi_f(y^2)\bmod2=p_f(y^2)=Q_f(\bar y).
\]
If the tensor sum in \eqref{eq:seven} vanished, the corresponding
character relation evaluated at fourth powers would give
\(\sum_{f\in U\nz}Q_f=0\). Take independent \(a,b\in U\) and
choose \(v\in V\) so that evaluation at \(v\) on \(U\) has kernel
\(\gen{a,b}\). Contracting the tensor relation with \(v\) gives
\(\sum_{f(v)=1,\ f\in U}Q_f=0\). Subtraction yields
\[
                      Q_a+Q_b+Q_{a+b}=0.
\]
Where \(a=0\) and \(b=1\) the last two terms vanish, so \(g_a\)
vanishes there. This set spans \(\ker a\), contrary to the choice
of \(g_a\).
\end{proof}

\section{The order of the derived subgroup}\label{sec:flags}

The tensors above are indexed by the union of the radicals, with zero omitted.
Our first task is to find enough independent tensors in this union
to prove \(\log\ord{P'}\ge\ell^2\). At the same time we must keep
track of a subspace inside a single radical, where the stronger
constraint \eqref{eq:seven} is available.

\begin{proposition}\label{prop:outside}
There exist a form \(\omega\in\A\) and an \(s\)-dimensional subspace
\(T\le\rad\omega\) such that
\[
                    R(\D)\ge R(T\nz)+\Delta .
\]
\end{proposition}

To see how to choose \(T\), consider a flag
\(0=Y_0<Y_1<\cdots<Y_m=\gen{\D}\) with \(\dim Y_i=i\).
Write \(n_i=\ord{\D\cap(Y_i\setminus Y_{i-1})}\) and let
\(b(n)\) be the least dimension of a binary space containing \(n\)
distinct nonzero vectors. Thus \(b(0)=0\) and
\[
          b(n)=\lceil\log(n+1)\rceil=1+\lfloor\log n\rfloor
                    \qquad(n\ge1).
\]
Projecting the first tensor factor from \(Y_i\) to \(Y_i/Y_{i-1}\)
kills all tensors from \(Y_{i-1}\). The \(n_i\) new tensors project
to the distinct nonzero functions \(Q_f\), since the quotient has
only one nonzero vector. Consequently
\begin{equation}\label{eq:increment}
 R(\D\cap Y_i)-R(\D\cap Y_{i-1})\ \ge\ b(n_i).
\end{equation}

For comparison, Fedorov \cite[Theorems~1 and~3]{FedorovII}
bounds the dimension of a constant-rank family with prescribed
dimension of the intersection of its radicals. The following
lemma concerns their union, and allows the rank to vary.

\begin{lemma}\label{lem:flag}
Let \(r,s\ge0\) be integers, let \(Y\) have dimension \(2r+s\) over
\(\F\), and let \(\B\subseteq\Alt(Y)\) be a nonempty affine space of
forms of rank at most \(2r\). The bound \(2r\) need not be attained.
Put
\[
          D=\bigcup_{A\in\B}(\rad A)\nz,\qquad m=\dim\gen{D}.
\]
There is a complete flag \((Y_i)_{0\le i\le m}\) in \(\gen D\) such
that \(Y_s\le\rad A\) for some \(A\in\B\), each
\(n_i=\ord{D\cap(Y_i\setminus Y_{i-1})}\) is positive, and
\begin{equation}\label{eq:flag}
        \sum_{i=s+1}^{m} b(n_i)\ \ge\ \dim\B-r(r-1).
\end{equation}
\end{lemma}

\begin{proof}
We induct on \(\dim Y\). If \(D\) is empty, then \(s=0\) and the
assertion is \eqref{eq:nonsingular}, including the case \(Y=0\).

For \(f\in D\) let \(\B_f\) be the affine subspace of forms killing
\(f\). Regard these forms as forms on \(Y/\gen f\), without changing
the dimension of the family or the ranks of the forms. Let \(D_f\)
be the union of their nonzero radical vectors in the quotient, and
put \(m'=\dim\gen{D_f}\).
To lift a flag in \(\gen{D_f}\), start with \(Y_1=\gen f\), take
inverse images of the successive subspaces, and extend the resulting
flag to \(\gen D\) by adjoining one vector of \(D\) at a time.
Both lifts of any vector in \(D_f\) are killed by the same member
of \(\B_f\). Hence a layer containing \(n>0\) vectors of \(D_f\)
lifts to one containing at least \(2n\) vectors of \(D\). Its
contribution increases by at least one, since
\[
             b(2n)=b(n)+1\qquad(n\ge1).
\]
Each of the \(m-m'-1\) appended layers contributes at least one as well.

Suppose first that \(s>0\). Choose \(f\) minimizing
\(c=\dim\B-\dim\B_f\). Counting incidences between forms and nonzero
vectors in their radicals gives
\[
   (2^s-1)\ord\B \le \sum_{u\in D}\ord{\B_u}
                   \le (2^m-1)2^{-c}\ord\B .
\]
Thus \(2^{m}>2^c(2^s-1)\ge2^{c+s-1}\), so \(m-s\ge c\).
Apply the induction hypothesis to \(\B_f\) with parameters \(r,s-1\).
The inverse image of the selected \((s-1)\)-space gives \(Y_s\) in
one radical. The \(m'-s+1\) layers counted by induction each gain
at least one, and all appended layers count. The sum in
\eqref{eq:flag} is therefore at least
\[
 \dim\B_f-r(r-1)+(m'-s+1)+(m-m'-1)
       =\dim\B-r(r-1)+m-s-c .
\]

Suppose next that \(s=0\) and \(D\ne\varnothing\). Choose any \(f\in D\).
The codimension of \(\B_f\) is at most \(2r-1\), since evaluation at
\(f\) takes values in the annihilator of \(f\). The quotient has odd
dimension \(2r-1\), so its alternating forms have rank at most \(2r-2\).
Apply induction with parameters \(r-1,1\). All layers of the lifted
flag count. Keeping just the contribution of \(\gen f\) and the terms
counted by induction gives at least
\[
  1+\dim\B_f-(r-1)(r-2)\ \ge\ \dim\B-r(r-1).
\]
In both cases every layer is nonempty, as required.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:outside}]
Apply Lemma~\ref{lem:flag} to \(\A\) on \(Y=V^*\) and take \(T=Y_s\).
Then \(\D\cap Y_s=T\nz\). Sum \eqref{eq:increment} over \(i>s\)
and use \eqref{eq:flag}.
\end{proof}

\begin{corollary}\label{cor:derived}
With \(P,w,\ell\) as in \eqref{eq:minimal} for \(p=2\), one has
\(\log\ord{P'}\ge\ell^2\).
\end{corollary}
\begin{proof}
Let \(T=Y_s\) as above. For \(i\le s\) the entire layer
\(Y_i\setminus Y_{i-1}\) lies in \(\D\), so
\(b(n_i)=b(2^{i-1})=i\). Thus \eqref{eq:increment} gives
\(R(T\nz)\ge\binom{s+1}{2}\). Propositions~\ref{prop:characters}
and~\ref{prop:outside} give
\[
     \log\ord N\ge R(\D)\ge \Delta+R(T\nz)
                         \ge\Delta+\binom{s+1}{2}.
\]
The first identity of \eqref{eq:balance} proves the assertion.
\end{proof}

\section{The order of the group and the case of equality}\label{sec:inside}

Corollary~\ref{cor:derived} gives the required group order as soon
as \(s\le 2+t\), by \eqref{eq:balance}. To treat larger radicals
and analyze equality, we strengthen the count inside the space
\(T\) found in Proposition~\ref{prop:outside}.

\subsection{Contraction along a hyperplane}

For \(U\le T\) and \(v\in V\) put
\[
 \begin{aligned}
     B(U)&=R(U\nz)+R(U\cap\D_+),\\
     H(U,v)&=\gen{Q_f:f\in U,\ f(v)=1},\\
     \rho(U)&=\max_{v\in V}\dim H(U,v).
 \end{aligned}
\]
Let \(\dim U=j>0\), and suppose that evaluation at \(v\) is nonzero
on \(U\). Its kernel \(U_0\) in \(U\) is a hyperplane. Contraction of
the first tensor factor by \(v\) kills all tensors from \(U_0\) and has
image \(H(U,v)\) on the span for \(U\). Applying the same argument
to the second rank in \(B(U)\) gives
\begin{equation}\label{eq:gain}
   B(U)-B(U_0)\ge
      \dim H(U,v)+
      \begin{cases}
       1&\text{if some } f\in U\cap\D_+ \text{ satisfies }f(v)=1,\\
       0&\text{otherwise}.
      \end{cases}
\end{equation}
There are \(2^{j-1}\) distinct nonzero functions in the defining set
of \(H(U,v)\), so its dimension is at least \(j\). Along a descending
flag in \(T\), these contributions already give \(\binom{s+1}{2}\).
We must decide when \(\rho(U)\) is strictly greater than \(j\).
Recall that every linear functional on \(U\) is evaluation at
some \(v\in V\).

\begin{lemma}\label{lem:descent}
If \(\rho(U)=\dim U\), then \(\rho(J)=\dim J\) for every nonzero subspace
\(J\le U\).
\end{lemma}
\begin{proof}
It suffices to consider a hyperplane \(J\) in \(U\), cut out by
evaluation at \(b\in V\). Put \(j=\dim U\).
Suppose \(\dim H(J,v)\ge j\) for some \(v\).
Then \(H(U,v)\) and \(H(U,v+b)\) both contain \(H(J,v)\), so all
three spaces agree and have dimension \(j\).
Each \(f\in U\setminus J\) takes value one on exactly one of \(v,v+b\).
Thus all \(2^{j-1}\) distinct nonzero functions indexed by
\(U\setminus J\) belong to the common space and span it.
They vanish at \(b\), since \(Q_f=(1+f)g_f\) and \(f(b)=1\).

It follows that the generators \(Q_f\) of \(H(J,v)\) also vanish at
\(b\). For these indices \(f(b)=0\), hence \(g_f(b)=0\).
Each generator is therefore invariant under translation by \(b\).
This contradicts the presence in the same space of any \(Q_f\) with
\(f\notin J\), since translation by \(b\) takes its nonempty support
into its zero set.
\end{proof}

The equality case in dimension three has a strong consequence.
There are seven nonzero indices in \(U\), of which each nonzero
functional selects four. The nonvanishing in \eqref{eq:seven} will
force six of the functions to have a common linear factor.

\begin{lemma}\label{lem:three}
Suppose \(\dim U=\rho(U)=3\) and \eqref{eq:seven} holds for \(U\).
Then some \(f_0\in U\nz\) satisfies
\begin{equation}\label{eq:exception}
             Q_f=(1+f)f_0\qquad
                    (f\in U\nz,\ f\ne f_0).
\end{equation}
\end{lemma}
\begin{proof}
We use the following observation. If \(f,f_0,u\) are independent
and \(Q_f\) vanishes on
\[
                \{v:f(v)=f_0(v)=0,\ u(v)=1\},
\]
then \(Q_f=(1+f)f_0\). Indeed this set spans
\(\ker f\cap\ker f_0\), since its differences fill the kernel of
\(u\) there. On the set, \(g_f=Q_f=0\). Hence
\(g_f\in\gen{f,f_0}\setminus\gen f\), as required.

Contracting the nonzero sum \eqref{eq:seven} by a suitable \(v\in V\)
gives a nonzero sum of the four functions indexed by \(f(v)=1\).
These four distinct nonzero
functions span a three-dimensional space. They admit a relation,
but no relation with one, two or four terms. Write the resulting
relation as
\[
                         Q_a+Q_b+Q_c=0 .
\]
The distinct indices \(a,b,c\) are independent since all take value
one at \(v\). Set \(f_0=a+b+c\). Where \(a=f_0=0\) and \(b=1\), we
have \(c=1\), so \(Q_b=Q_c=0\) and hence \(Q_a=0\). The observation
gives \eqref{eq:exception} for \(a\) and by symmetry for \(b,c\).

Put \(x=f_0+a\) and \(y=f_0+b\). Choose \(v'\in V\) such that
\((a(v'),b(v'),c(v'))=(1,1,0)\). The indices taking value one at
\(v'\) are exactly \(a,b,x,y\).
Both \(Q_x,Q_y\) lie outside
\(\gen{Q_a,Q_b}=\{0,Q_a,Q_b,Q_c\}\).
The four functions span only three dimensions, so \(Q_x+Q_y\)
lies in \(\gen{Q_a,Q_b}\) and vanishes on \(\ker f_0\).
In particular \(Q_x=0\) wherever \(x=f_0=0\) and \(y=1\).
Since \(x,f_0,y\) are independent, the observation gives
\(Q_x=(1+x)f_0\). Permuting \(a,b,c\) proves the formula for all
six required indices.
\end{proof}

\subsection{The extra dimensions}

Set
\[
              q=2+\min\{t,1\},\qquad x_+=\max\{0,x\}.
\]
The distinction between \(q=2\) and \(q=3\) comes from the
information about fourth powers available when \(F=P'\).

\begin{lemma}\label{lem:strict}
If \(j=\dim U>q\) and \(U\) contains at most one vector of
\(\D_+\), then \(\rho(U)>j\).
\end{lemma}
\begin{proof}
Suppose \(\rho(U)=j\). By Lemma~\ref{lem:descent} each three-dimensional
subspace \(J\le U\) has \(\rho(J)=3\).

If \(t=0\), Proposition~\ref{prop:characters}\textup{(ii)} gives
\eqref{eq:seven} on each such \(J\). By Lemma~\ref{lem:three},
for \(f\in J\setminus\gen{f_0}\) the polar forms of \(Q_f\) and
\(Q_{f+f_0}\) both equal \(f\wedge f_0\). This contradicts
the distinctness of the polar forms proved after \eqref{eq:polar}.

If \(t>0\), then \(j\ge4\). Let \(c\) be the unique index in
\(U\cap\D_+\) if it exists, and otherwise take any \(c\in U\nz\).
Choose a three-dimensional subspace \(J\le U\) avoiding \(c\).
By Proposition~\ref{prop:characters}\textup{(ii)} and
Lemma~\ref{lem:three}, \(J\) has a distinguished index \(f_0\)
satisfying \eqref{eq:exception}. Write \(J=K\oplus\gen{f_0}\)
with \(\dim K=2\), and let \(J'=K\oplus\gen{c+f_0}\).
Then \(J'\) also avoids \(c\) and \(J\cap J'=K\).
Let \(f'_0\) be the corresponding index of \(J'\).
Choose \(f\in K\nz\) different from \(f'_0\). Applying
\eqref{eq:exception} in both spaces gives
\[
                    (1+f)(f_0+f'_0)=0.
\]
Thus \(f_0+f'_0\) vanishes on \(\ker f\), which implies
\(f_0\in f'_0+\gen f\subset J'\). This contradicts \(f_0\notin K\).
\end{proof}

\begin{proposition}\label{prop:inside}
For \(U\le T\) of dimension \(j\), let \(\epsilon(U)\) be one if
\(U\cap\D_+\ne\varnothing\) and zero otherwise. Then
\begin{equation}\label{eq:inside}
       B(U)\ge\binom{j+1}{2}+(j-q)_+ +\epsilon(U).
\end{equation}
\end{proposition}
\begin{proof}
If \(U\) contains at most one index of \(\D_+\), so does every
subspace of \(U\). Descend to zero by taking at each step the
kernel of an evaluation maximizing \(\dim H(U,v)\) on the current
space. In dimension \(i>0\), contraction in the first term
\(R(U\nz)\) alone gives a gain of at least \(i\), and at least
\(i+1\) if \(i>q\) by Lemma~\ref{lem:strict}. Summing gives
the first two terms of \eqref{eq:inside}. The second rank
\(R(U\cap\D_+)\) contributes at least \(\epsilon(U)\).

For the remaining case use induction on \(j\). Choose distinct
\(f,k\in U\cap\D_+\) and \(v\) with \(f(v)=1\), \(k(v)=0\).
Then \(U_0=U\cap\ker(\operatorname{ev}_v)\) still contains \(k\),
so \(\epsilon(U_0)=\epsilon(U)=1\). Inequality \eqref{eq:gain}
gives \(B(U)-B(U_0)\ge j+1\). This suffices since
\((j-q)_+-(j-1-q)_+\le1\).
\end{proof}

\subsection{Sharpness and equality}

\begin{proof}[Proof of Theorem~\ref{thm:width}]
First suppose \(E\) is a \(2\)-group. Take \(w\in E'\) of length
at least \(h\) and \(P\) as in \eqref{eq:minimal}. Let
\(\epsilon=1\) if \(\D_+\ne\varnothing\), and put \(\epsilon=0\)
otherwise. Propositions~\ref{prop:characters}, \ref{prop:outside}
and~\ref{prop:inside} imply
\begin{equation}\label{eq:strong}
 \begin{aligned}
 \log\ord N
     &\ge R(\D)+R(\D_+)\\
     &\ge \Delta+R(T\nz)+R(\D_+)\\
     &\ge \Delta+\binom{s+1}{2}+(s-q)_++\epsilon .
 \end{aligned}
\end{equation}
Indeed, if \(T\) meets \(\D_+\), the last unit is included in
\eqref{eq:inside}. If \(\D_+\) is nonempty and disjoint from \(T\),
then \(R(\D_+)\ge1\) and \(B(T)=R(T\nz)\).
Since \(q\le2+t\), this proves \eqref{eq:target}. By
\eqref{eq:balance} we have the stronger estimates
\[
 \begin{aligned}
    \log\ord{P'}&\ge\ell^2+(s-q)_++\epsilon,\\
    \log\ord P &\ge\ell^2+2\ell-2+(2+t-s)_++\epsilon .
 \end{aligned}
\]
Now \(\ell\ge h\), \(P'\le E'\) and \(P\le E\), proving
\eqref{eq:orders}.

If \(\ord E=2^{h^2+2h-2}\), then \(P=E\), \(\ell=h\) and
\(\D_+=\varnothing\). Every inequality in \eqref{eq:strong} is
an equality, since any slack would make the order bound strict.
In particular \(\log\ord N=R(\D)\). The surjection \eqref{eq:epi}
is therefore an isomorphism onto a product of groups of order two.
Conjugation acts on each coordinate by the identity or inversion,
by Lemma~\ref{lem:inversion}. These actions coincide on a group of
order two, so \(N\le Z(E)\). Since \([E,E']\le N\), the class is
at most three. Proposition~\ref{prop:class-two} excludes class two
and below.

The group of Proposition~\ref{prop:example} has width at least
\(h\). The bound just proved on the derived subgroup at \(h+1\)
excludes larger width, so it realizes both minima.

Finally, a finite nilpotent group is the direct product of its Sylow
subgroups. Its width is the maximum of their widths, as one sees by
padding shorter products with trivial commutators. If a Sylow
\(p\)-subgroup \(L\) has width at least \(h\), then
\begin{equation}\label{eq:old}
        \ord{L'}\ge p^{h(h-1)+1},\qquad \ord L\ge p^{h^2+1}.
\end{equation}
The first inequality is Bonner's \cite[Corollary~2.7]{Bonner},
recalled in Appendix~\ref{app:bounds}. For the second,
Proposition~\ref{prop:length} applied to \(L\) gives
\(\cw(L)\le\dim_{\mathbb F_p}(L/(L^pL'))\), hence
\(\ord{L/L'}\ge p^h\).
This generator bound also follows from Stroud's theorem
\cite[Introduction, (B)]{NS}.

For \(p\ge3\), both inequalities in \eqref{eq:old} give strict
improvements over \eqref{eq:orders}, since \(3>2^{3/2}\) and,
for \(h\ge3\),
\[
    \tfrac32\bigl(h(h-1)+1\bigr)>h^2,\qquad
    \tfrac32(h^2+1)\ge h^2+2h.
\]
Thus the \(2\)-group case gives the asserted bounds in general,
and a group attaining the minimum order must itself be a \(2\)-group.
\end{proof}

\section{Cocycles and surface relations}\label{sec:surfaces}

We first identify the surface phase with a product of commutators.
We then use the Schur multiplier to pass from an arbitrary finite
group to a \(p\)-group without losing the lower bound on genus.

\subsection{The surface relation}

We explain the link between cocycle evaluation and
\eqref{eq:wall}, following the polygon description of discrete
torsion \cite[\S2]{Aspinwall}. Write \(\mathbb T\) for the circle
group. A normalized \(2\)-cocycle \(\alpha:G\times G\to\mathbb T\)
satisfies
\[
 \alpha(u,v)\alpha(uv,w)=\alpha(v,w)\alpha(u,vw),
 \qquad \alpha(u,1)=\alpha(1,u)=1.
\]
Every cocycle can be normalized by dividing by the constant
coboundary \(\alpha(1,1)\). If its values lie in a subgroup
\(\Gamma\le\mathbb T\), the normalized cocycle defines a
central extension \(\Gamma\times_\alpha G\) with multiplication
\[
      (\xi,u)(\eta,v)=(\xi\eta\alpha(u,v),uv).
\]
Conversely a section \(s\) of a central extension by \(\Gamma\), with
\(s(1)=1\), determines \(\alpha\) by \(s(u)s(v)=\alpha(u,v)s(uv)\).
Changing the section multiplies the cocycle by a coboundary
\(\delta b(u,v)=b(u)b(v)/b(uv)\).

Order the vertices of a triangulated surface. A flat edge labeling
satisfies \(g_{ji}=g_{ij}^{-1}\) and \(g_{ij}g_{jk}=g_{ik}\) on each
triangle. Lift the labels to the extension, using the inverse lift
on reversal. The product around each triangle is central. For vertices
\(0<1<2\), using the section on increasing edges gives
\[
           s(g_{01})s(g_{12})s(g_{02})^{-1}
                      =\alpha(g_{01},g_{12})
\]
in the positive orientation, and the inverse in the other orientation.
The product over the surface is independent of the lifts, since changing
one multiplies the two incident factors by inverse scalars.

On any triangulated disk, the product of the triangle factors equals
the lifted boundary product. Indeed, flatness gives
\(g_{ij}=t_i^{-1}t_j\), where \(t_i\) is the product along any path
from a fixed vertex to \(i\). This is independent of the path since
the disk is simply connected and triangle moves preserve the product.
For arbitrary lifts of the \(t_i\), write
\(\widetilde g_{ij}=\widetilde t_i^{-1}c_{ij}\widetilde t_j\)
with \(c_{ij}\in\Gamma\). The triangle factors are products of the
central \(c_{ij}\), and all interior factors cancel in pairs.
This also proves invariance under subdivision, by applying the disk
identity to each subdivided triangle with boundary lifts chosen to
preserve the original edge products.

Cut the surface, after subdivision if needed, to a fundamental
polygon with positively oriented boundary word
\(\prod_i [a_i,b_i]\). Paired sides have inverse lifted products.
The disk identity gives the surface phase
\[
           \Phi_\alpha(a_1,b_1,\ldots,a_g,b_g)
                =\prod_{i=1}^g[\widetilde a_i,\widetilde b_i]\in\Gamma .
\]
This formula also shows that adding trivial pairs preserves the phase.
The triangle formula makes it multiplicative in \(\alpha\), and a
coboundary evaluates to one.

In the quantum double model, the face constraints impose flatness on
the edge labels, and the vertex constraints impose invariance under
\(g_{ij}\mapsto k_i g_{ij}k_j^{-1}\) \cite{Kitaev}. Thus the orbit
sums of flat configurations form a ground-space basis. Setting the
labels on a spanning tree to \(1\) leaves only simultaneous conjugation
of the based holonomies. In the polygon presentation there is one
vertex, the \(2g\) edge generators \(a_i,b_i\), and a single face
relation \(\prod_i[a_i,b_i]=1\). Hence every tuple satisfying the
relation gives a flat connection. The lifted boundary product is
central and therefore constant on each orbit. The \emph{cocycle wall}
multiplies each edge configuration by the product over all triangles
of \(\alpha(g_{01},g_{12})\) or its inverse according to orientation.
On a flat orbit sum it acts by \(\Phi_\alpha\), which is \(1\) for
the trivial connection.

For the kernel \(\{1,-1\}\) this proves \eqref{eq:wall}. Conversely,
the lifts in any expression for the nontrivial kernel element give
a tuple on the quotient. Thus the first detection genus of the sign
cocycle equals the length of that element whenever it belongs to
the derived subgroup.

\subsection{A prime-order kernel}

Let \(F_g(G)\) be the subgroup of the Schur multiplier \(H_2(G,\Z)\)
generated by the images of fundamental classes of closed connected
oriented surfaces of genus at most \(g\) under maps to \(BG\).
In this notation, the phase of a circle-valued \(2\)-cocycle is
the value of a character of \(H_2(G,\Z)\) on the surface class.
Indeed, in the normalized bar complex a symbol containing an
identity entry is zero. A normalized cocycle assigns
\(\alpha(a,b)\) to \([a\mid b]\). The cocycle identity says exactly
that this assignment is trivial on each boundary
\[
   \partial[a\mid b\mid c]=[b\mid c]-[ab\mid c]+[a\mid bc]-[a\mid b].
\]
An ordered triangle with flat edge labels contributes
\([g_{01}\mid g_{12}]\) with its orientation sign. This gives the
asserted character evaluation by the triangle formula.

\begin{lemma}\label{lem:sylow}
Let \(G\) be finite and \(h\ge2\). If \(F_{h-1}(G)\ne H_2(G,\Z)\),
there are a prime \(p\), a central extension \(H\) of \(G\) by
\(\mu_p\) and a Sylow \(p\)-subgroup \(P\le H\) such that
\[
  \mu_p\le P',\qquad \cl_P(z)\ge h\quad(1\ne z\in\mu_p),\qquad
  \ord G\ge\ord P/p .
\]
Here \(\mu_p\) is the group of \(p\)-th roots of unity. The inverse
image of \(Z(G)\) in \(H\) is \(Z(H)\).
\end{lemma}
\begin{proof}
Since \(G\) is finite, each normalized bar chain group \(C_i\)
is free abelian of finite rank. The nonzero finitely generated
abelian group \(H_2(G,\Z)/F_{h-1}(G)\) has a quotient \(\mu_p\)
for some prime \(p\). Pull this quotient map back to the group of
cycles \(Z_2\). It extends to \(C_2\) since
\(C_2/Z_2\cong\partial C_2\) is free abelian. The extension is
trivial on \(\partial C_3\) because it agrees with the quotient map
on cycles. Its values on \([a\mid b]\) therefore form a normalized
\(2\)-cocycle \(\beta\) with values in \(\mu_p\). Its phase is
trivial on every surface of genus less than \(h\).

Take \(H=\mu_p\times_\beta G\) with section \(s(a)=(1,a)\).
In the abelianization of \(H\), written additively, the image of
\(\beta(a,b)\) is
\[
              \overline{s(a)}+\overline{s(b)}-\overline{s(ab)}.
\]
This is the image of \(\partial[a\mid b]\) under the homomorphism
\(C_1\to H/H'\) induced by \([a]\mapsto\overline{s(a)}\).
Hence \(\beta(Z_2)=\mu_p\) maps trivially to \(H/H'\).

Fix a generator \(z\) of \(\mu_p\).
Let \(P\) be a Sylow \(p\)-subgroup of \(H\). It contains \(z\) by
centrality, and \(P/\mu_p\) is a Sylow \(p\)-subgroup of \(G\).
In fact \(z\in P'\), as one sees by transfer. For left
coset representatives \(t_i\) of \(P\) in \(H\), write
\(x t_i=t_{\sigma_x(i)}p_i(x)\) with \(p_i(x)\in P\). The map
\(x\mapsto\prod_i p_i(x)\bmod P'\) is a homomorphism, since
\(p_i(xy)=p_{\sigma_y(i)}(x)p_i(y)\).
It kills \(H'\) and sends \(z\) to \(z^{[H:P]}P'\). The index is
prime to \(p\), proving the assertion.

Every commutator expression in \(P\) for any nonidentity kernel
element projects to a tuple with nontrivial \(\beta\)-phase.
Its length is therefore at least \(h\), and
\(\ord G=\ord H/p\ge\ord P/p\). Finally all torus phases are trivial,
so lifts of commuting pairs commute. Thus every lift of a central
element is central, proving the last assertion.
\end{proof}

\subsection{The two sign cocycles}

Take the two groups \(E\) of Section~\ref{sec:examples} at \(p=2\)
and in each case put \(G=E/\gen z\) for the indicated central
involution. Both quotients have a sign cocycle first detected in
genus \(h\) by \eqref{eq:wall}. We identify the cocycles explicitly.

\smallskip
\noindent\emph{The class-two example.}
In Section~\ref{subsec:triangular} take \(k=h\).
The quotient \(H(\gamma)/\gen z\) realizes
the commutator relations of Kobayashi and Barkeshli \cite[(B1)]{KB}
with involutory generators and all unlisted basic commutators trivial.
Indeed, write \(P_i,Q_i\) for the images of the lifts of \(q_i,p_i\),
respectively, with central coordinate zero. Set \(c_i=[P_i,Q_i]\)
and \(x_j=c_1\cdots c_j\), with \(x_0=1\). In the quotient \(x_h=1\) and
\(c_i=x_{i-1}x_i\). The \(x_j\) for \(1\le j<h\), together with
\([P_j,P_k]\) and \([P_j,Q_k]\) for \(j<k\), form a basis of the
image of \(C\) by \eqref{eq:tri}.

Let \(\lambda\) read the coefficient of \(c_1\) in \(C\) before
quotienting, in the basis of surviving coordinate wedges, and let
\(u,v\) be the \(P_1,Q_1\) coordinates. The section specified by
\(\lambda+uv=0\) is well defined since multiplication by \(z\)
changes \(\lambda\) by one. In \eqref{eq:group} the cross term for
\(\lambda\) is \(v(g)u(g')\), so the section gives precisely the
sign \((-1)^{u(g)v(g')}\) of \cite[(B2)]{KB}.

\smallskip
\noindent\emph{The class-three example.}
Use the notation of Section~\ref{subsec:construction}, with
\(z\) as in \eqref{eq:element}.
The functional \(A\wedge B\) on \(\ext V\) vanishes on \(S\) and
annihilates the three generators of \(L\) after passage to \(C\).
It thus defines \(\theta:C/L\to\F\), with
\(\theta(\pi_0(\Omega))=1\). Set
\[
         q(v,c,r_1,r_2,r_3)=\theta(c).
\]
For \(e,e'\in E\) projecting to \(v,v'\in V\), the order of the
basis in \eqref{eq:group} gives
\[
         q(ez)=q(e)+1,\qquad
         q(ee')=q(e)+q(e')+A(v)B(v').
\]
Each element of \(G\) has a unique lift with \(q=0\).
The section given by these lifts has cocycle
\begin{equation}\label{eq:examplephase}
              \alpha(u,u')=(-1)^{A(\bar u)B(\bar u')},
\end{equation}
where \(\bar u\) denotes the image in \(V\) under the quotient
\(G\to V\). Thus the reduction in the order of the gauge group retains
the cup-product form of the phase in \cite[Appendix~B]{KB}.
On each ordered triangle the sign depends only on \(A(\bar g_{01})\)
and \(B(\bar g_{12})\).

For a commutator, \eqref{eq:group} gives
\(q([e,e'])=(A\wedge B)(v,v')\). Since \(q\) is additive on \(E'\)
and \(q(z)=1\), the exponent of the surface sign is
\[
          \sum_{i=1}^g (A\wedge B)(\bar a_i,\bar b_i).
\]
For the tuple in Section~\ref{subsec:construction}, only the pair
over \((p_1,q_1)\) contributes.

\begin{proof}[Proof of Theorem~\ref{thm:genus}]
A cocycle first detected in genus \(h\) gives a character of
\(H_2(G,\Z)\) trivial on \(F_{h-1}(G)\) but nontrivial on \(F_h(G)\).
More generally, assume only that \(F_{h-1}(G)\ne H_2(G,\Z)\), and
take \(p,H,P\) from Lemma~\ref{lem:sylow}. Then \(\cw(P)\ge h\).
For \(p=2\), Theorem~\ref{thm:width} gives
\(\ord G\ge\ord P/2\ge 2^{h^2+2h-3}\).
For odd \(p\), \eqref{eq:old} gives
\[
             \ord G\ge\ord P/p\ge p^{h^2}>2^{h^2+2h-3},
\]
since \(3>2^{3/2}\) and \(h^2/2-2h+3>0\).

If \(G'\le Z(G)\), then \(H'\le Z(H)\) by the last assertion
of Lemma~\ref{lem:sylow}. Proposition~\ref{prop:class-two} gives
\[
            \ord G\ge\ord P/p\ge p^{h^2+2h-1}.
\]
The two sign cocycles above attain the respective bounds.
At the unrestricted minimum, \(p=2\) and \(\ord P=\ord H\).
Hence \(H=P\) has class three by Theorem~\ref{thm:width}, and
its quotient \(G\) has class three as well, since a smaller class
would contradict the second bound.
\end{proof}

The proof gives a sharp order threshold for the generation of
the Schur multiplier. Barge and Ghys \cite[\S2, Theorem~2.1]{BG}
constructed, for each \(g\), a finitely generated infinite nilpotent
group for which \(F_g(G)\) is proper. For finite groups, Samperton
\cite[\S3.1]{Samperton} computed that \(F_2(G)=H_2(G,\Z)\) through
order \(243\). The threshold for \(F_2(G)\) is \(4096\).

\begin{corollary}\label{cor:homology}
For \(h\ge3\), the least order of a finite group \(G\) with
\(F_{h-1}(G)\ne H_2(G,\Z)\) is \(2^{h^2+2h-3}\).
At this order \(F_h(G)=H_2(G,\Z)\).
\end{corollary}
\begin{proof}
The lower bound was proved under precisely this hypothesis in
the proof of Theorem~\ref{thm:genus}. At the asserted order,
\eqref{eq:examplephase} detects a class outside \(F_{h-1}(G)\).
Applying the bound with \(h+1\) in place of \(h\) proves the
last assertion.
\end{proof}

\appendix
\section{Two auxiliary bounds}\label{app:bounds}

For completeness we give proofs of the two estimates used from
the literature. Only the finite-field case of the first is needed.

\subsection{Nonsingular alternating forms}

Let \(Y\) have dimension \(2r\) over \(\mathbb F_q\) and let
\(\B\subseteq\Alt(Y)\) be a nonempty affine space of nonsingular
forms. We prove \eqref{eq:nonsingular} by a variant of Fedorov's
inverse evaluation argument \cite[Lemma~2 and \S3]{Fedorov},
\cite[Lemmas~4--5]{FedorovII}. We fix a covector first and then
choose a large fiber.

The case \(r=0\) is immediate. Assume \(r\ge1\) and argue by induction.
Write \(S\) for the translation space of \(\B\).
For a fixed \(0\ne y\in Y^*\), put
\[
                J=\{u\in Y^*: y\wedge u\in S\},\qquad j=\dim J .
\]
For \(A\in\B\), take \(x\) with \(A(x,-)=y\). Then \(y(x)=0\) and,
for \(u\in J\), \(c\in\mathbb F_q\),
\[
                (A+c\,y\wedge u)(x,-)=(1-cu(x))y .
\]
Nonsingularity forces \(u(x)=0\), so \(x\in J^\perp\setminus\{0\}\).
We claim that for some \(x\) the nonempty affine fiber defined by
\(A(x,-)=y\) has codimension at most \(2r-j-1\) in \(\B\).
There are fewer than \(q^{2r-j}\)
possible \(x\). Some fiber therefore contains more than
\(q^{\dim\B-(2r-j)}\) forms, proving the claim.
On the chosen fiber the forms induce nonsingular alternating forms on
\(\ker y/\gen{x}\), since the orthogonal complement of \(\ker y\)
under each form is \(\gen{x}\). The kernel of restriction on the
translation space of the fiber is \(y\wedge J\). Indeed, a form
vanishing on \(\ker y\times\ker y\) is a wedge with \(y\), as is seen
in a basis adapted to \(\ker y\). Conversely each \(y\wedge u\) with
\(u\in J\) kills \(x\). This kernel has dimension \(j-1\), and the
inductive bound on the image gives
\[
        \dim\B\le(2r-j-1)+(j-1)+(r-1)(r-2)=r(r-1).
\]

\subsection{The estimate for odd primes}

For the first inequality of \eqref{eq:old} we recall the polynomial
method of Gallagher \cite[Theorem~1b]{Gallagher} and Bonner
\cite[Corollary~2.7]{Bonner}. Let \(P\) be a finite \(p\)-group
for any prime \(p\), and fix \(w\in P'\) of length at least
\(h\ge2\).
In the complex group algebra put
\[
              M=\frac{1}{\ord{P}^2}\sum_{x,y\in P}[x,y].
\]
In an irreducible unitary representation \(\rho\) of dimension \(d\)
and character \(\chi\), this central element acts by \(d^{-2}\).
Indeed, averaging conjugation by \(\rho(x)\) sends a matrix \(X\)
to \((\operatorname{tr}X/d)I\), since the average commutes with the
representation and has the same trace. Here a commuting matrix is
scalar because any eigenspace is invariant. The averaging operator
on matrices is a projection of rank one. Taking its trace gives
\(\ord{P}^{-1}\sum_x\ord{\chi(x)}^2=1\), since conjugation by
\(\rho(x)\) has trace \(\chi(x)\overline{\chi(x)}\). Averaging
\(\rho([x,y])\) first over \(x\) now gives
\(\chi(y)\rho(y)^{-1}/d\). Its average over \(y\) has trace \(1/d\),
which proves the assertion.

We recall why \(d\) is a power of \(p\). We may work with the image
group \(J=\rho(P)\) and induct on its order. The abelian case follows
by simultaneous diagonalization. Otherwise choose a nonidentity
central coset \(aZ(J)\) of \(J/Z(J)\). The subgroup
\(\gen{a,Z(J)}\) is normal and abelian and does not act by scalars.
Its simultaneous eigenspaces are permuted transitively by \(J\),
since the sum over each orbit is invariant. The stabilizer of one
eigenspace acts irreducibly on it, for the translates of any proper
nonzero invariant subspace would sum to a proper nonzero
\(J\)-invariant subspace. The stabilizer is proper, so both the
dimension of this eigenspace and the number of its translates are
powers of \(p\).

Consider the polynomial of degree \(h-1\)
\[
          f(X)=\left(X-\tfrac12 p^{-2(h-1)}\right)
                       \prod_{j=1}^{h-2}(X-p^{-2j}).
\]
It vanishes at \(p^{-2j}\) for \(1\le j\le h-2\). On the interval
\([0,p^{-2(h-1)}]\) its absolute value is at most
\(\tfrac12 p^{-h(h-1)}\). Also
\[
         f(1)\ge 1-\sum_{j\ge1}p^{-2j}\ge \tfrac23 .
\]
Every power \(M^i\) with \(0\le i<h\) has zero coefficient at \(w\)
by the length assumption. Thus left multiplication by \(w^{-1}f(M)\) has trace
zero on \(\C[P]\), since its diagonal entries are that coefficient.
On the \(P'\)-fixed subspace, of dimension \(\ord{P/P'}\), it acts
by \(f(1)\). The orthogonal complement is a sum of irreducible
representations of dimension greater than one, by successively taking
invariant orthogonal complements. On each of these \(w^{-1}\) acts
unitarily and the scalar for \(f(M)\) has absolute value at most
\(\tfrac12 p^{-h(h-1)}\). Comparing the traces gives
\[
      \ord{P/P'} f(1)
      \le \bigl(\ord P-\ord{P/P'}\bigr)\tfrac12 p^{-h(h-1)}.
\]
Consequently \(\ord{P'}>p^{h(h-1)}\), giving the first bound in
\eqref{eq:old} by integrality of \(\log_p\ord{P'}\).

\end{document}